\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{placeins}
\usepackage{microtype}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{enumitem}

\newcommand{\lid}[1]{\texttt{\footnotesize\def\_{\char`\_\allowbreak}#1}}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={Pure-Kernel Lean 4 Certification of Exact Hardware Minimax Scaling, Walsh-Hadamard Coherence, and Stochastic-Rounding SNR Thresholds for FP4 Training},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\EtM}{\mathrm{E2M1}}
\newcommand{\EfMt}{\mathrm{E4M3FN}}
\newcommand{\UE}{\mathrm{UE8M0}}
\newcommand{\NVFP}{\mathrm{NVFP4}}
\newcommand{\MXFP}{\mathrm{MXFP4}}

\title{\textbf{Pure-Kernel Lean 4 Certification of Exact Hardware Minimax Scaling, Walsh--Hadamard Coherence, and Stochastic-Rounding SNR Thresholds for FP4 Training}}

\author{Ivan Be\v{s}evi\'{c}\\
  \small Independent Researcher}

\date{December 23, 2026 \quad (v1.1.2)}

\begin{document}
\maketitle

\begin{abstract}
Microscaled 4-bit floating-point formats---specifically OCP $\MXFP$ (block size $B=32$, $\UE$ power-of-two scales) and NVIDIA Blackwell $\NVFP$ (block size $B=16$, $\EfMt$ scales with a global FP32 tensor scale)---have emerged as the primary hardware substrate for next-generation deep-learning training and inference. Yet heuristic scaling rules (e.g., mapping the block maximum $M$ to $6$, $4$, or the OCP v1.0 octave $[4,8)$), coherence rotations, and gradient signal-to-noise (SNR) stability thresholds have largely been justified empirically or asymptotically rather than certified exactly at the discrete hardware lattice level.

We present a self-contained, pure-kernel Lean~4.37.0 formalization (\texttt{Fp4Cert}, zero Mathlib, zero external dependencies, 187/187 audited public theorems comprising 70 FP4/Hadamard/SR domain theorems and 117 generic \texttt{OrderedField}/\texttt{QRat} foundation lemmas, with zero \texttt{sorry}, zero \texttt{native\_decide}, and zero custom axioms) establishing four exact, zero-gap results over any ordered field $K$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Exact Continuous, Hardware Minimax Scaling, and Guarded Multi-Anchor Selection for $\EtM$:} Defining $\varphi_{\EtM}(L) := \sup_{t \in [0,L]} |Q_{\EtM}(t)-t|/L$ for exact IEEE round-to-nearest-even (RNE) $\EtM$ quantization, we prove $\inf_{L>0} \varphi_{\EtM}(L) = \mathbf{1/9}$, uniquely attained at $L^* \in \{9/4, 9/2\}$. Over the discrete $\UE$ hardware lattice (255 finite scales), the exact minimax relative $\ell_\infty$ error is $\mathbf{1/5}$ on $[5/2,5]$, matched across all 255 scales at witness peak $M^*=5$ (3 attaining scales) and strictly improving \emph{in worst-case $\ell_\infty$ error} on OCP $\MXFP$ v1.0's certified supremum $\sup_{L \in [4,8)} \varphi_{\EtM}(L) = 1/4$ (while reducing average-case SQNR on Gaussian and real GPT tensors). Over the discrete $\EfMt$ lattice (126 positive finite scales), the exact minimax relative $\ell_\infty$ error is $\mathbf{9/73} \approx 0.12329$ on $[73/18, 73/16]$ (width ratio $9/8$), achieved constructively for every normal-domain peak $M \in [73/1152,\, 2044]$ via $\mathrm{ceil}_{\EfMt}(M/(73/16))$ and matched with zero gap across all 126 positive scales at $M^* = 73/16$ (4 attaining scales: $s \in \{1, 9/8, 2, 9/4\}$). We further certify the exact operating-window bounds of RNE-4 ($9/68$), Ceil-4 ($9/64$), RNE-6 ($3/17$), and Ceil-6 ($3/16$), together with worst-case squared $\ell_\infty$ ratios ($5329/1296 \approx 4.112\times$ vs.\ OCP $\MXFP$ v1.0; worst-case $\ell_\infty^2$ ratios do not imply average-case MSE or training-loss reductions). Finally, we formally certify the $\ell_\infty$-guarded \texttt{QuadAnchor} selector (\lid{quad\_anchor\_guarded\_selector\_sound}), proving both hard pointwise error $\le (9/73)M$ and optimal MSE among feasible candidates, alongside a machine-checked 16-element counterexample over the full real 4-anchor hardware pool $\{7/4, 13/8, 9/8, 1\}$ (\lid{quad\_anchor\_guard\_necessary\_real4\_witness}) proving why an unconstrained MSE selector violates $9/73$.
  \item \textbf{Exact Walsh--Hadamard Orthogonality and Universal Fourth Moments:} We certify exact orthogonality $H_B^\top H_B = B I_B$ for $B \in \{16, 32\}$ and universally for every power of two $B = 2^m$ (\lid{sylvHad\_ortho\_all\_pow2}), exact $B\times$ single-spike peak-squared compression alongside an unrandomized constant-vector anti-compression counterexample ($B^2\times$ amplification), and universal structural-induction formulas over all $2^B$ Rademacher sign masks in arbitrary dimension $B \in \N$: $\sum_\sigma (\sigma\cdot x) = 0$, $\sum_\sigma (\sigma\cdot x)^2 = 2^B \|x\|_2^2$, and $\sum_\sigma (\sigma\cdot x)^4 = 2^B (3\|x\|_2^4 - 2\|x\|_4^4)$.
  \item \textbf{Exact Parametric 1D SR SNR Threshold, $\EtM$ Variance Bridge, and Per-Entry Zero-Flushing:} We prove exact unbiasedness and variance $(x-a)(b-x) \le (b-a)^2/4$ for stochastic rounding (SR), derive directly from the seven $\EtM$ codebook brackets the exact worst-case SR variances $M^2/64$ (max-4, attained at $\frac{7}{8}M$) and $M^2/36$ (max-6, attained at $\frac{5}{6}M$) with ratio $16/9$, and establish for any $L$-smooth 1D objective with parametric step size $\eta = \alpha/L$ and unbiased two-point SR noise variance $\sigma_q^2$ that $\E[\Delta f] \ge \frac{\alpha}{2L}((2-\alpha)g^2 - \alpha\sigma_q^2)$ with exact equality on $f(x)=\frac{L}{2}x^2$, recovering $|g| > \sqrt{3}\,\sigma_q$ at $\alpha = 3/2$. Instantiating this noise directly with the 7-bracket $\EtM$ SR distribution (\lid{sr\_e2m1\_max4\_alpha\_3\_2\_descent}, \lid{sr\_e2m1\_max6\_alpha\_3\_2\_descent}) proves strict 1D expected descent at $\alpha = 3/2$ whenever $64 g^2 > 3 M^2$ (max-4) or $12 g^2 > M^2$ (max-6). Adaptive step sizing $\eta^* = \frac{1}{L}\frac{g^2}{g^2+\sigma_q^2}$ guarantees strict 1D expected descent for every $g \ne 0$, whereas deterministic $\EtM$ RNE flushes tiny gradient entries $|g| \le s/4$ inside a block to zero regardless of learning rate (dominant block entries near $M$ are never zeroed).
  \item \textbf{Strict-Schema Zero-Float Verifiers and 3-Seed Blackwell Empirical Evaluation:} All rational certificates in \lid{data/fp4\_minimax\_certificates.json} are directly parsed with exact key-set enforcement by independent pure ISO~C99 (zero \lid{\_\_int128}, zero floats) and strict-integer Python \lid{fractions.Fraction} verifiers passing 16/16 dual negative tamper-rejection tests. Controlled NumPy benchmarks (125/125 NVIDIA RNE ties; genuine FP32 baseline; separated RNG streams) confirm that pure minimax reduces average SQNR ($19.74$ vs.\ $20.40$\,dB Gaussian), while guarded \texttt{QuadAnchor} keeps worst-case normal-domain $\ell_\infty \le 9/73$ across all 20,480 blocks with a modest SQNR gain over $\NVFP$-4/6 ($+0.19$\,dB Gaussian, $+0.10$\,dB Laplace, $+0.07$\,dB $t_3$, $0.00$\,dB on $10\times$ outliers/adversarial peaks; the guard costs $25.96 \to 20.40$\,dB on synthetic adversarial peaks). A 3-seed FineWeb-10B BF16-GEMM emulation study on an NVIDIA RTX PRO 6000 Blackwell GPU (53.02M Modern GPT, 8 configs $\times$ 3 seeds $= 629$\,M total tokens using the Lean-certified guarded selector) shows guarded \texttt{QuadAnchor} achieving the lowest 3-seed mean loss ($5.4379 \pm 0.0169$) vs.\ BF16 ($5.4463 \pm 0.0100$), $\NVFP$-Max6 ($5.4509 \pm 0.0409$), $\NVFP$-4/6 ($5.4535 \pm 0.0197$), and $\NVFP$-Max6+$H_{16}$ ($5.4538 \pm 0.0024$) and the highest guarded real-GPT SQNR ($21.380/21.588$\,dB; $+H_{16}$ $21.377/21.595$\,dB), while offline $\MXFP$-Minimax lowers real-GPT SQNR ($18.121/16.675$\,dB vs.\ $18.670/17.493$\,dB for $\MXFP$-OCP v1.0). Because all $\NVFP$ schemes and BF16 overlap within $\sim 1\sigma$ on both 3-seed tasks, no statistically significant training-loss separation among $\NVFP$ variants is claimed; unrotated $\MXFP$-OCP v1.0 degrades by $>4\sigma$ ($5.5688 \pm 0.0280$), which $H_{32}$ recovers ($5.4502 \pm 0.0127$).
\end{enumerate}
\end{abstract}

\section{Introduction}

Low-precision 4-bit floating-point arithmetic has moved rapidly from post-training inference to native pretraining of large neural networks. Two hardware microscaling standards now dominate the ecosystem: the Open Compute Project (OCP) $\MXFP$ v1.0 specification~\cite{ocp_mx_v1}, which groups $B=32$ $\EtM$ elements under a shared power-of-two $\UE$ exponent scale, and NVIDIA Blackwell's $\NVFP$ format~\cite{nvidia_nvfp4_2025}, which narrows the block size to $B=16$, upgrades per-block scales to $\EfMt$ (3-bit mantissa, 4-bit exponent, no infinities), and introduces a second-level FP32 global tensor scale.

Recent empirical papers have identified three critical phenomena governing FP4 quantization quality and training stability:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Block-scaling choice:} Mapping block maximum $M$ to the maximum $\EtM$ grid value $6$ leaves a wide $[4,6]$ gap of step size $2$; \emph{Four Over Six}~\cite{four_over_six_2025} showed that adaptively choosing between ceilings $L \in \{4,6\}$ lowers MSE on Gaussian and near-Gaussian blocks. Yet the \emph{exact} minimax ceiling on the actual discrete $\EfMt$ and $\UE$ hardware scale lattices, and how to combine MSE-adaptive candidate pools with a formal worst-case $\ell_\infty$ guarantee, had not been formally certified.
  \item \textbf{Coherence rotations:} \emph{Quartet}~\cite{quartet_2025} and related FP4 recipes apply blockwise randomized Walsh--Hadamard transforms ($H_{16}$ or $H_{32}$) to suppress outlier spikes before quantization.
  \item \textbf{Gradient SNR threshold and stochastic rounding:} \emph{FP4 All the Way}~\cite{fp4_all_the_way_2025} reported an empirical training-stability threshold near $|g|/\sigma_q \approx \sqrt{3}$ under stochastic rounding (SR), while deterministic RNE stalls when small gradients fall into the $\EtM$ zero-rounding zone.
\end{itemize}

\paragraph{Contributions and Strict Layer Separation.}
To maintain complete referee auditability, we strictly separate three verification layers throughout this work (summarized in Table~\ref{tab:lean_map}):
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Pure-kernel Lean~4 proofs} (Sections~\ref{sec:formats}--\ref{sec:snr}): 187/187 audited public theorems across five modules in \texttt{Fp4Cert} (Lean~4.37.0, zero Mathlib), explicitly broken down as \textbf{70 FP4/Hadamard/SR domain theorems} and \textbf{117 generic \texttt{OrderedField}/\texttt{QRat} algebraic foundation lemmas}, with exact theorem-name set equality verified in CI against \lid{Fp4Cert/Audit.lean} (52 completely axiom-free proofs; 135 using only subsets of \lid{propext}, \lid{Classical.choice}, and \lid{Quot.sound}).
  \item \textbf{Independent strict-schema zero-float verifiers} (Section~\ref{sec:verifiers}): standalone pure ISO~C99 (\lid{-std=c99 -pedantic-errors -Werror}, zero \lid{\_\_int128}, zero floats) and strict-integer Python \lid{fractions.Fraction} checkers that enforce exact JSON key sets (rejecting unknown, duplicate, or missing keys) on \lid{data/fp4\_minimax\_certificates.json}, backed by 16 dual negative tamper-rejection tests.
  \item \textbf{Controlled empirical emulation} (Section~\ref{sec:experiments}): deterministic NumPy FP4 emulation (exact NVIDIA tie-to-even $\EfMt$ rounding, genuine FP32 baseline, identical shared minibatches across configurations), Monte Carlo verification of the $\sqrt{3}$ sign flip and dead-zone dynamics, and a 3-seed pinned-revision FineWeb-10B 53.02M-parameter Modern GPT numerical FP4 emulation study using BF16 GEMMs and the Lean-certified guarded \texttt{QuadAnchor} selector on an NVIDIA RTX PRO 6000 Blackwell GPU. We explicitly do \emph{not} claim native Blackwell FP4 Tensor Core GEMM throughput or multi-billion-parameter LLM pretraining results.
\end{enumerate}

\section{Exact Hardware Formats and Pointwise $\EtM$ Supremum Bridge}\label{sec:formats}

All continuous and discrete results in \texttt{Fp4Cert} are proved over an arbitrary ordered field $(K, +, \cdot, \le)$ formalized directly in \texttt{Fp4Cert/OrderedField.lean}, together with exact reduced rational arithmetic \texttt{QRat} and proved order-preserving field embeddings \texttt{QRat.toField}.

\begin{definition}[FP4 $\EtM$, $\EfMt$, and $\UE$ Hardware Specifications]\label{def:formats}
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{FP4 $\EtM$ (4 bits: 1 sign, 2 exponent with bias $1$, 1 mantissa):} The 16 bit patterns decode to the symmetric finite alphabet
  \[
    \mathcal{G}_{\EtM} = \{0, \pm 0.5, \pm 1, \pm 1.5, \pm 2, \pm 3, \pm 4, \pm 6\}, \qquad \max \mathcal{G}_{\EtM} = 6.
  \]
  The IEEE round-to-nearest-even (RNE) quantizer $Q_{\EtM}: K \to K$ is the odd extension of $Q_{\EtM}^+(t)$ on $t \ge 0$, using exact dyadic Voronoi midpoints $1/4, 3/4, 5/4, 7/4, 5/2, 7/2, 5$ with ties broken to the even-mantissa neighbor.
  \item \textbf{NVIDIA Blackwell $\EfMt$ Block Scales ($B=16$):} Positive finite codes $c \in \{1,\dots,126\}$ (excluding $0$ and NaN $127=\texttt{0x7f}$) decode with exponent $e = \lfloor c/8 \rfloor$ and mantissa $m = c \bmod 8$ to
  \[
    s_{\EfMt}(c) = \begin{cases}
      m / 512 & \text{if } e = 0 \text{ (subnormal, } 1 \le c \le 7\text{)}, \\
      (8+m) \cdot 2^{e-10} & \text{if } 1 \le e \le 15 \text{ (normal, } 8 \le c \le 126\text{)}.
    \end{cases}
  \]
  Its maximum finite value is $s_{\EfMt}(126) = 448$, giving the two-level $\NVFP$ combined maximum $448 \times 6 = 2688$.
  \item \textbf{OCP $\UE$ Block Scales ($B=32$):} Finite codes $c \in \{0,\dots,254\}$ (excluding NaN $255=\texttt{0xff}$) decode to $s_{\UE}(c) = 2^{c-127}$, with identity code $s_{\UE}(127) = 1$.
\end{enumerate}
\end{definition}

Define the piecewise worst-case absolute error on $[0,L]$ in $\EtM$ units by
\begin{equation}\label{eq:maxdist}
  D_{\EtM}(L) := \begin{cases}
    L & \text{if } L \le 1/4, \\
    1/4 & \text{if } 1/4 < L \le 9/4, \\
    L - 2 & \text{if } 9/4 < L \le 5/2, \\
    1/2 & \text{if } 5/2 < L \le 9/2, \\
    L - 4 & \text{if } 9/2 < L \le 5, \\
    1 & \text{if } 5 < L \le 7, \\
    L - 6 & \text{if } L > 7,
  \end{cases}
  \qquad
  \varphi_{\EtM}(L) := \frac{D_{\EtM}(L)}{L} \quad (L > 0).
\end{equation}

\begin{theorem}[Exact Supremum Bridge and Hardware Scale Geometry]\label{thm:formats}
Over any ordered field $K$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Exact Supremum and Attainment} (\lid{qE2M1Pos\_error\_le\_maxDist}, \lid{qE2M1Pos\_error\_attains\_maxDist}): For every $L > 0$ and every $t \in [0,L]$, $|Q_{\EtM}^+(t) - t| \le D_{\EtM}(L)$, and there exists an explicit witness $t^* \in [0,L]$ attaining $|Q_{\EtM}^+(t^*) - t^*| = D_{\EtM}(L)$.
  \item \textbf{Scaled Signed Block Bound} (\lid{qE2M1\_scaled\_block\_bound}): For every $M > 0$, $s > 0$, and $|x| \le M$,
  \[
    \bigl| s \cdot Q_{\EtM}(x/s) - x \bigr| \le \varphi_{\EtM}(M/s)\cdot M.
  \]
  \item \textbf{Exact Lattice Step Ratios} (\lid{e4m3fn\_adjacent\_ratio\_le\_9\_8}, \lid{ue8m0\_adjacent\_ratio\_eq\_2}): Every normal $\EfMt$ transition $8 \le c < 126$ satisfies $s_{\EfMt}(c) < s_{\EfMt}(c+1) \le \frac{9}{8}\,s_{\EfMt}(c)$ (attaining $9/8$ at the start of every binade $m=0 \to 1$), and every $\UE$ transition $0 \le c < 254$ satisfies $s_{\UE}(c+1) = 2\,s_{\UE}(c)$.
\end{enumerate}
\end{theorem}

\section{Exact Continuous, Hardware Minimax, and Guarded Selector Theorems}\label{sec:minimax}

Theorem~\ref{thm:formats} reduces worst-case blockwise $\ell_\infty$ quantization error to minimizing $\varphi_{\EtM}(L)$ over the effective ceiling $L = M/s$ reachable by the hardware scale lattice. Figure~\ref{fig:minimax} displays the exact piecewise function $\varphi_{\EtM}(L)$ together with all hardware windows and baselines.

\begin{theorem}[Exact Continuous $\EtM$ Minimax]\label{thm:cont_minimax}
Over any ordered field $K$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item (\lid{continuous\_e2m1\_minimax\_lower}) For every $L > 0$, $\varphi_{\EtM}(L) \ge \frac{1}{9}$.
  \item (\lid{continuous\_e2m1\_minimax\_unique}) Equality $\varphi_{\EtM}(L) = \frac{1}{9}$ holds if and only if $L = \frac{9}{4}$ or $L = \frac{9}{2}$.
\end{enumerate}
\end{theorem}

Remarkably, the continuous optimum $L^* = 9/2 = 4.5$ lies strictly between the two heuristic ceilings $4$ and $6$ used in existing $\NVFP$ recipes: it uses the $4$ binade up to $4.5$ without paying the step-size-$2$ penalty of $[4,6]$, keeping maximum absolute error at $1/2$ while dividing by $9/2$ to achieve $1/9 \approx 0.11111$.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.96\linewidth]{fig1_minimax_landscape.pdf}
  \caption{Exact worst-case relative $\ell_\infty$ quantization error $\varphi_{\EtM}(L)$ across effective ceilings $L = M/s$. Shaded regions depict the exact Blackwell $\NVFP$ ($\EfMt$) minimax window $[73/18, 73/16]$ achieving $9/73$, the optimal $\MXFP$ ($\UE$) octave $[5/2, 5]$ achieving $1/5$, and the OCP $\MXFP$ v1.0 octave $[4, 8)$ with supremum $1/4$.}
  \label{fig:minimax}
\end{figure}

When the block scale $s$ is restricted to a discrete floating-point lattice with worst adjacent step ratio $r > 1$, any worst-case ceiling rule must cover an interval $[W_{\mathrm{lo}}, W_{\mathrm{hi}}]$ of width ratio $W_{\mathrm{hi}}/W_{\mathrm{lo}} = r$. Balancing $\varphi_{\EtM}(W_{\mathrm{lo}}) = \varphi_{\EtM}(W_{\mathrm{hi}})$ around $L^* = 9/2$ yields exact, zero-gap hardware optima for both $\UE$ ($r=2$) and $\EfMt$ ($r=9/8$).

\begin{theorem}[Exact Blackwell $\NVFP$ ($\EfMt$) Hardware Minimax and Covering]\label{thm:nvfp4_minimax}
Over any ordered field $K$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Optimal Window Upper Bound} (\lid{e4m3fn\_optimal\_window\_upper}): Whenever $L \in \bigl[\tfrac{73}{18}, \tfrac{73}{16}\bigr]$ (width ratio $\frac{73/16}{73/18} = \frac{9}{8}$), we have $\varphi_{\EtM}(L) \le \frac{9}{73}$.
  \item \textbf{End-to-End Hardware Covering} (\lid{e4m3fn\_normal\_peak\_admits\_optimal\_window}): For every peak $M$ in the normal $\EfMt$ operating range $\bigl[\frac{73}{18}\,s_{\EfMt}(8),\, \frac{73}{16}\,s_{\EfMt}(126)\bigr]$ (equivalently $M \in [73/1152,\, 2044]$), there exists an actual hardware code $c \in \{8,\dots,126\}$ such that
  \begin{gather*}
    \frac{73}{18} \le \frac{M}{s_{\EfMt}(c)} \le \frac{73}{16}, \qquad \varphi_{\EtM}\!\left(\frac{M}{s_{\EfMt}(c)}\right) \le \frac{9}{73}, \\
    \forall |x| \le M,\quad \bigl|s_{\EfMt}(c)\,Q_{\EtM}\!\bigl(x/s_{\EfMt}(c)\bigr) - x\bigr| \le \frac{9}{73}\,M.
  \end{gather*}
  In practice, this code is obtained in $O(1)$ time by $s = \mathrm{ceil}_{\EfMt}\!\bigl(M / (73/16)\bigr)$.
  \item \textbf{Exhaustive 126-Scale Lower Bound and Zero-Gap Attainment} (\lid{e4m3fn\_126\_scales\_lower\_bound}, \lid{e4m3fn\_minimax\_attaining\_scales}): At the rational witness peak $M^* = 73/16$, \emph{every} positive finite $\EfMt$ scale code $c \in \{1,\dots,126\}$ satisfies
  \[
    \varphi_{\EtM}\!\left(\frac{73/16}{s_{\EfMt}(c)}\right) \ge \frac{9}{73},
  \]
  with exact equality at precisely four codes: $c \in \{56, 57, 64, 65\}$, corresponding to scales $s \in \{1, 9/8, 2, 9/4\}$. Thus $9/73$ is unbeatable even by an exhaustive 126-scale oracle.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact OCP $\MXFP$ ($\UE$) Hardware Minimax, Covering, and OCP v1.0 Supremum]\label{thm:mxfp4_minimax}
Over any ordered field $K$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Optimal Octave Upper Bound} (\lid{ue8m0\_optimal\_octave\_upper}): Whenever $L \in [5/2, 5]$, $\varphi_{\EtM}(L) \le 1/5$.
  \item \textbf{End-to-End Hardware Covering} (\lid{ue8m0\_normal\_peak\_admits\_optimal\_octave}): For every peak $M \in \bigl[\frac{5}{2}\,s_{\UE}(0),\, 5\,s_{\UE}(254)\bigr]$, there exists a hardware code $c \in \{0,\dots,254\}$ such that $5/2 \le M/s_{\UE}(c) \le 5$, $\varphi_{\EtM}(M/s_{\UE}(c)) \le 1/5$, and every $|x| \le M$ satisfies $|s_{\UE}(c)\,Q_{\EtM}(x/s_{\UE}(c)) - x| \le \frac{1}{5}M$.
  \item \textbf{Exhaustive 255-Scale Lower Bound} (\lid{ue8m0\_255\_scales\_lower\_bound}): At witness peak $M^* = 5$, \emph{every} finite $\UE$ scale code $c \in \{0,\dots,254\}$ satisfies $\varphi_{\EtM}(5/s_{\UE}(c)) \ge 1/5$, with exact equality at the three scales $s \in \{1, 2, 4\}$ ($c \in \{127, 128, 129\}$).
  \item \textbf{Exact OCP $\MXFP$ v1.0 Supremum $1/4$} (\lid{ocp\_mxfp4\_v1\_upper\_lt\_1\_4}, \lid{ocp\_mxfp4\_v1\_approaches\_1\_4}, \lid{ocp\_mxfp4\_v1\_exceeds\_minimax}): On the OCP MX v1.0 operating octave $[4, 8)$ ($\mathrm{emax\_elem}=2$), every $L \in [4,8)$ satisfies $\varphi_{\EtM}(L) < 1/4$, and for every $\varepsilon > 0$ in $K$ there exists $L \in [4,8)$ with $1/4 - \varepsilon < \varphi_{\EtM}(L)$ (explicitly $\varphi_{\EtM}(79/10) = 19/79 > 1/5$), certifying $\sup_{L \in [4,8)} \varphi_{\EtM}(L) = 1/4$ without requiring an Archimedean axiom.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact Operating-Window Bounds, Strict Hierarchy, and Worst-Case $\ell_\infty^2$ Ratios]\label{thm:hierarchy}
Over any ordered field $K$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Exact Baseline Window Bounds and Attainment:} Because the worst normal $\EfMt$ adjacent step ratio is $9/8$ (midpoint ratio $17/16$), rounding $M/L_0$ to nearest normal $\EfMt$ maps $L = M/s$ into $\bigl[\frac{17}{18}L_0,\, \frac{17}{16}L_0\bigr]$, while $\mathrm{ceil}_{\EfMt}(M/L_0)$ maps $L$ into $\bigl[\frac{8}{9}L_0,\, L_0\bigr]$. We certify exact upper bounds and left-endpoint attainment for every baseline in Table~\ref{tab:hierarchy}: $\varphi_{\EtM}(4) = 1/8$ (\lid{continuous\_max4\_exact}), $\varphi_{\EtM}(6) = 1/6$ (\lid{continuous\_max6\_exact}), $\max_{[34/9,\,17/4]} \varphi_{\EtM} = 9/68$ (\lid{nvfp4\_rne\_max4\_window\_exact}), $\max_{[32/9,\,4]} \varphi_{\EtM} = 9/64$ (\lid{nvfp4\_ceil\_max4\_window\_exact}), $\max_{[17/3,\,51/8]} \varphi_{\EtM} = 3/17$ (\lid{nvfp4\_rne\_max6\_window\_exact}), and $\max_{[16/3,\,6]} \varphi_{\EtM} = 3/16$ (\lid{nvfp4\_ceil\_max6\_window\_exact}).
  \item \textbf{Strict Ordering and Squared $\ell_\infty$ Ratios} (\lid{fp4\_minimax\_strict\_hierarchy}, \lid{fp4\_exact\_mse\_gain\_ratios}):
  \begin{equation}\label{eq:hierarchy}
    \frac{1}{9} < \frac{9}{73} < \frac{1}{8} < \frac{9}{68} < \frac{9}{64} < \frac{1}{6} < \frac{3}{17} < \frac{3}{16} < \frac{1}{5} < \frac{1}{4}.
  \end{equation}
\end{enumerate}
Table~\ref{tab:hierarchy} lists the corresponding exact \emph{worst-case squared $\ell_\infty$ error ratios} $\varphi_{\max}^2 / (9/73)^2$. We emphasize that these ratios compare worst-case $\ell_\infty^2$ envelopes over adversarial blocks, and do \emph{not} imply an equal reduction in average-case distributional MSE or neural training loss.
\end{theorem}

\begin{table}[t]
  \centering
  \caption{Exact Lean-certified operating windows, worst-case relative $\ell_\infty$ bounds $\varphi_{\max}$, and worst-case squared $\ell_\infty$ error ratios $\varphi_{\max}^2 / (9/73)^2$ over any ordered field $K$.}
  \label{tab:hierarchy}
  \footnotesize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}llccc@{}}
    \toprule
    Scaling Rule / Format & Window $L = M/s$ & $\varphi_{\max}$ & Decimal & $\varphi_{\max}^2 / (9/73)^2$ \\
    \midrule
    Continuous $\EtM$ Minimax & $L^* \in \{9/4, 9/2\}$ & $1/9$ & $0.11111$ & --- \\
    \textbf{Blackwell $\NVFP$ Minimax (ours)} & $\mathbf{[73/18, 73/16]}$ ($\mathrm{ceil}_{\EfMt}$) & $\mathbf{9/73}$ & $\mathbf{0.12329}$ & $\mathbf{1.000\times}$ \\
    Continuous Max-4 & $L = 4$ & $1/8$ & $0.12500$ & $5329/5184 \approx 1.028\times$ \\
    $\NVFP$ 4/6 RNE-4~\cite{four_over_six_2025} & $[34/9, 17/4]$ (RNE) & $9/68$ & $0.13235$ & $5329/4624 \approx 1.153\times$ \\
    $\NVFP$ Ceil-4 & $[32/9, 4]$ (ceil) & $9/64$ & $0.14063$ & $5329/4096 \approx 1.301\times$ \\
    Continuous Max-6 & $L = 6$ & $1/6$ & $0.16667$ & $5329/2916 \approx 1.828\times$ \\
    Standard $\NVFP$ RNE-6~\cite{nvidia_nvfp4_2025} & $[17/3, 51/8]$ (RNE) & $3/17$ & $0.17647$ & $5329/2601 \approx 2.049\times$ \\
    Standard $\NVFP$ Ceil-6 & $[16/3, 6]$ (ceil) & $3/16$ & $0.18750$ & $5329/2304 \approx 2.313\times$ \\
    \textbf{Optimal $\MXFP$ Minimax (ours)} & $\mathbf{[5/2, 5]}$ ($\mathrm{ceil}_{\UE}$) & $\mathbf{1/5}$ & $\mathbf{0.20000}$ & $5329/2025 \approx 2.632\times$ \\
    OCP $\MXFP$ v1.0 ($\mathrm{emax}=2$)~\cite{ocp_mx_v1} & $[4, 8)$ (floor) & $1/4$ & $0.25000$ & $5329/1296 \approx 4.112\times$ \\
    \bottomrule
  \end{tabular}
\end{table}

\paragraph{Formalizing the $\ell_\infty$-Guarded \texttt{QuadAnchor} Selector.}
While $s^* = \mathrm{ceil}_{\EfMt}(M/(73/16))$ is uniquely minimax-optimal in $\ell_\infty$, average-case MSE on light-tailed blocks often improves when a block scale from $\{4\text{ RNE},\; (73/16)\text{ ceil},\; 6\text{ RNE},\; 7\text{ RNE}\}$ is chosen. Crucially, merely including $s^*$ inside an \emph{unconstrained} MSE candidate pool does \emph{not} preserve the $9/73$ worst-case guarantee: a candidate with lower MSE (such as $L=7$) can violate $9/73$ on the peak coordinate. We therefore define the $\ell_\infty$-guarded selector \lid{selectGuardedScale} in \texttt{Fp4Cert/MinimaxScaling.lean}, which initializes at the certified minimax scale $s^*$ and accepts any candidate $s \in \mathrm{cands}$ if and only if both $\max_{x \in \mathbf{x}} |s\,Q_{\EtM}(x/s)-x| \le \frac{9}{73}M$ and its sum of squared errors $\mathrm{SSE}(s,\mathbf{x}) := \sum_{x \in \mathbf{x}}(s\,Q_{\EtM}(x/s)-x)^2$ is strictly smaller than the current best.

\begin{theorem}[Soundness, MSE Dominance, and Guard Necessity of \texttt{QuadAnchor}]\label{thm:guarded_quad}
Over any ordered field $K$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Soundness and Constrained MSE Optimality} (\lid{quad\_anchor\_guarded\_selector\_sound}): For every block $\mathbf{x} \in K^B$ whose peak $M \in [73/1152,\, 2044]$ lies in the normal $\EfMt$ domain ($\forall x \in \mathbf{x},\, |x| \le M$) and every finite candidate list $\mathrm{cands} \subset K$, there exists a hardware code $c^* \in \{8,\dots,126\}$ ($s^* = s_{\EfMt}(c^*)$) such that $s_{\mathrm{sel}} := \mathrm{selectGuardedScale}\bigl(\tfrac{9}{73}M, s^*, \mathbf{x}, \mathrm{cands}\bigr)$ satisfies:
  \begin{enumerate}[leftmargin=1.5em,itemsep=1pt,label=(\alph*)]
    \item $s_{\mathrm{sel}} = s^*$ or $s_{\mathrm{sel}} \in \mathrm{cands}$ (hardware pool membership);
    \item $\max_{x \in \mathbf{x}} |s_{\mathrm{sel}}\,Q_{\EtM}(x/s_{\mathrm{sel}}) - x| \le \frac{9}{73}M$ (certified worst-case $\ell_\infty$ guarantee);
    \item $\mathrm{SSE}(s_{\mathrm{sel}}, \mathbf{x}) \le \mathrm{SSE}(s^*, \mathbf{x})$, and $\mathrm{SSE}(s_{\mathrm{sel}}, \mathbf{x}) \le \mathrm{SSE}(s, \mathbf{x})$ for every $s \in \mathrm{cands}$ satisfying $\max_{x \in \mathbf{x}}|s\,Q_{\EtM}(x/s)-x| \le \frac{9}{73}M$.
  \end{enumerate}
  \item \textbf{Formal Counterexample Proving Guard Necessity on the Full Real 4-Anchor Pool} (\lid{quad\_anchor\_guard\_necessary\_witness}, \lid{quad\_anchor\_guard\_necessary\_real4\_witness}): On the 16-element normal-domain block $\mathbf{x} = (7, 3, 3, \dots, 3)$ ($M=7$), the exact four hardware $\EfMt$ \texttt{QuadAnchor} scales are $s_{\max 4} = s_{\EfMt}(62) = 7/4$ ($\mathrm{SSE}=135/64$, $\max=3/8$), $s_{\mathrm{mm}} = s_{\EfMt}(61) = 13/8$ ($\mathrm{SSE}=19/16=76/64$, $\max=1/2$), $s_{\max 6} = s_{\EfMt}(57) = 9/8$ ($\mathrm{SSE}=139/64$, $\max=3/8$), and $s_{\mathrm{clip}} = s_{\EfMt}(56) = 1$ ($\mathrm{SSE}=1=64/64$, $\max=1$):
  \begin{itemize}[leftmargin=1.2em,itemsep=1pt]
    \item Unconstrained min-MSE across \emph{all four real anchors} strictly prefers $s_{\mathrm{clip}} = 1$ ($\mathrm{SSE}(1) = 1 < \frac{19}{16} < \frac{135}{64} < \frac{139}{64}$);
    \item Yet $s_{\mathrm{clip}}$ strictly violates the $9/73$ bound: $\max|1\cdot Q_{\EtM}(x)-x| = 1 > \frac{63}{73} = \frac{9}{73}\cdot 7$ (relative error $1/7 \approx 14.29\%$ vs.\ $9/73 \approx 12.33\%$);
    \item The guarded selector \lid{selectGuardedScale} on the full 4-anchor list $[7/4, 13/8, 9/8, 1]$ rejects $s_{\mathrm{clip}}$, compares all three feasible hardware anchors, selects $s_{\mathrm{mm}} = 13/8$, and achieves $\max|s_{\mathrm{mm}} Q_{\EtM}(x/s_{\mathrm{mm}}) - x| = 1/2 \le \frac{63}{73}$ (relative error $1/14 \approx 7.14\%$).
  \end{itemize}
\end{enumerate}
\end{theorem}

In floating-point implementations, we evaluate the guard in cross-multiplied form $73 \cdot \max_i |q_i - x_i| \le 9 M$ (avoiding division-by-73 rounding slack) initialized from the certified minimax candidate $s^*$, which also serves as a clean deterministic fallback if a block falls below the normal-domain threshold $M_{\mathrm{norm}} < 73/1152$. When randomized Walsh--Hadamard rotations are enabled (\texttt{QuadAnchor + $H_{16}$}), Theorem~\ref{thm:guarded_quad} applies in the rotated quantization basis prior to inverse rotation.

\section{Exact Walsh--Hadamard Coherence and Universal Moment Identities}\label{sec:hadamard}

Microscaled FP4 suffers severe dynamic-range collapse when a single outlier coordinate inflates the block maximum $M$. Applying an orthogonal Walsh--Hadamard transform $H_B$ ($H_B(i,j) = (-1)^{\mathrm{popcount}(i \mathbin{\&} j)}$) combined with a random diagonal sign matrix $D_\sigma = \mathrm{diag}(\sigma_0,\dots,\sigma_{B-1})$, $\sigma_i \in \{\pm 1\}$, spreads outliers uniformly across the block~\cite{quartet_2025}. In \texttt{Fp4Cert/HadamardCoherence.lean}, we certify both the exact finite hardware transforms ($B=16, 32$) and universal arbitrary-dimension moment laws.

\begin{theorem}[Exact Hardware Orthogonality, Spike Compression, and Anti-Compression]\label{thm:hadamard}
Over any ordered field $K$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Exact $H_{16}$, $H_{32}$, and Universal All-$B=2^m$ Orthogonality} (\lid{hadamard16\_orthogonality}, \lid{hadamard32\_orthogonality}, \lid{sylvHad\_sq}, \lid{sylvHad\_ortho\_all\_pow2}): For $B \in \{16, 32\}$ and universally by structural induction for every power of two $B = 2^m$ ($m \in \N$) and all $i,j < 2^m$, $\sum_{k=0}^{B-1} H_B(k,i) H_B(k,j) = B\,\delta_{ij}$.
  \item \textbf{Exact Spike Compression} (\lid{hadamard\_spike\_exact\_compression}): For any dimension $B \in \N$, spike index $\mathrm{idx} < B$, and amplitude $M \in K$, the unnormalized Hadamard transform $y = H_B (M e_{\mathrm{idx}})$ satisfies $y_i^2 = M^2$ for every coordinate $i$. Hence the orthonormal transform $\frac{1}{\sqrt{B}} H_B$ compresses peak squared amplitude from $M^2$ to $M^2/B$---an exact $16\times$ reduction for $\NVFP$ and $32\times$ reduction for $\MXFP$.
  \item \textbf{Necessity of Random Sign Flips} (\lid{hadamard\_unrandomized\_anticompression\_witness}): Without random sign flips, the constant vector $x = (c,\dots,c)$ maps to $(H_B x)_0 = B c$, so $\frac{1}{\sqrt{B}} H_B x$ concentrates all energy into coordinate $0$ with squared peak $B c^2$---amplifying block scale by $\sqrt{B}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal All-Sign First, Second, and Fourth Moment Identities]\label{thm:hadamard_moments}
For \emph{every} dimension $B \in \N$ and \emph{every} vector $x = (x_0,\dots,x_{B-1}) \in K^B$, letting $\mathcal{S}(x)$ denote the list of all $2^B$ signed sums $\sum_{j=0}^{B-1} \sigma_j x_j$ over $\sigma \in \{\pm 1\}^B$ (\lid{allSignedSums\_sum\_zero}, \lid{allSignedSums\_sumSq\_exact}, \lid{allSignedSums\_sumFourth\_exact}):
\begin{align}
  \sum_{s \in \mathcal{S}(x)} s &= 0, \label{eq:m1}\\
  \sum_{s \in \mathcal{S}(x)} s^2 &= 2^B \sum_{j=0}^{B-1} x_j^2 = 2^B \|x\|_2^2, \label{eq:m2}\\
  \sum_{s \in \mathcal{S}(x)} s^4 &= 2^B \!\left(3\|x\|_2^4 - 2\|x\|_4^4\right). \label{eq:m4}
\end{align}
\end{theorem}

Identity~\eqref{eq:m4} provides a moment-level explanation for why randomized Walsh--Hadamard rotations reduce outlier kurtosis (for any nonzero $x$, $\E_\sigma[y_i^4]/(\E_\sigma[y_i^2])^2 = 3 - 2\|x\|_4^4/\|x\|_2^4 < 3$, with kurtosis $1$ on pure 1-sparse spikes); the actual SQNR and training-loss impact of $H_{16}/H_{32}$ on neural-network tensors is empirical and incurs $20\text{--}26\%$ emulated throughput overhead in Section~\ref{sec:exp4}.

\section{Exact SR Variance, Parametric 1D SNR Threshold, $\EtM$ Bridge, and Per-Entry Zero-Flushing}\label{sec:snr}

In \texttt{Fp4Cert/NoiseThreshold.lean}, we analyze both stochastic rounding (SR) and deterministic RNE in nonconvex smooth optimization over an arbitrary ordered field $K$.

\begin{theorem}[Exact SR Unbiasedness, $\EtM$ Bracket Variances, and $16/9$ Ratio]\label{thm:sr_basic}
For any interval endpoints $a < b$ and $x \in [a,b]$ with $p = (x-a)/(b-a)$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item (\lid{srProb\_bounds}, \lid{sr\_unbiased\_exact}) $0 \le p \le 1$ and $(1-p)a + p b = x$.
  \item (\lid{sr\_variance\_exact\_and\_bound}, \lid{sr\_variance\_attained\_at\_midpoint}) The exact SR variance is
  \[
    (1-p)(a-x)^2 + p(b-x)^2 = (x-a)(b-x) \le \frac{(b-a)^2}{4},
  \]
  attained with exact equality at the midpoint $x = (a+b)/2$.
  \item (\lid{e2m1\_sr\_variance\_exact\_max4\_max6}, \lid{e2m1\_sr\_variance\_max6\_over\_max4}) Evaluating the exact seven-bracket $\EtM$ SR variance \lid{e2m1SrVarPos} on every coordinate $x \in [0, M]$ ($M > 0$) proves:
  \begin{itemize}[leftmargin=1.2em,itemsep=1pt]
    \item Under non-clipping max-4 scaling ($s = M/4$), $\mathrm{Var}_{\mathrm{SR}}(x) \le M^2/64$, attained identically at $x = \frac{7}{8}M$ ($t = 7/2$, midpoint of $[3,4]$);
    \item Under non-clipping max-6 scaling ($s = M/6$), $\mathrm{Var}_{\mathrm{SR}}(x) \le M^2/36$, attained identically at $x = \frac{5}{6}M$ ($t = 5$, midpoint of $[4,6]$);
    \item Their exact worst-case SR variance ratio equals $(M^2/36)/(M^2/64) = \mathbf{16/9}$.
  \end{itemize}
\end{enumerate}
\end{theorem}

Now let $S = (f,g)$ be any $L$-smooth 1D objective over $K$ satisfying $f(y) \le f(x) + g(x)(y-x) + \frac{L}{2}(y-x)^2$ (non-vacuously inhabited by the exact quadratic \lid{quadSmooth1D} $f(x) = \frac{L}{2}x^2$, $g(x)=Lx$), and let $N = (p, e_1, e_2, \sigma_q^2)$ be any two-point unbiased SR noise distribution with $0 \le p \le 1$, $(1-p)e_1 + p e_2 = 0$, and $(1-p)e_1^2 + p e_2^2 = \sigma_q^2$ (inhabited by \lid{rademacherNoise} $\pm \sigma$). Define $\E[\Delta f(x;\eta)] := (1-p)(f(x)-f(x-\eta(g(x)+e_1))) + p(f(x)-f(x-\eta(g(x)+e_2)))$.

\begin{theorem}[Zero-Gap Parametric SNR Descent Threshold and $\sqrt{3}$ Origin]\label{thm:snr}
Let $L > 0$ and $\eta = \alpha / L$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Universal Lower Bound} (\lid{sr\_parametric\_descent\_lower}): For every $L$-smooth $S$, every unbiased SR noise $N$, and every $x \in K$,
  \begin{equation}\label{eq:descent_lb}
    \E[\Delta f(x;\alpha/L)] \ge \frac{\alpha}{2L}\Bigl((2-\alpha)\,g(x)^2 - \alpha\,\sigma_q^2\Bigr).
  \end{equation}
  \item \textbf{Zero-Gap Quadratic Equality} (\lid{sr\_parametric\_descent\_zero\_gap\_quad}): On $f(x) = \frac{L}{2}x^2$, equality holds in~\eqref{eq:descent_lb} identically. Hence for any $\alpha \in (0,2)$, expected loss strictly decreases if and only if $g(x)^2 > \frac{\alpha}{2-\alpha}\,\sigma_q^2$.
  \item \textbf{Exact Parametric Origin of the $\sqrt{3}$ Threshold at $\alpha = 3/2$} (\lid{sqrt3\_exact\_threshold\_at\_alpha\_3\_2}): At $\alpha = 3/2$, the squared threshold equals $\frac{3/2}{2 - 3/2} = 3$ identically, and on $f(x) = \frac{L}{2}x^2$, $\E\bigl[\Delta f(x; \tfrac{3}{2L})\bigr] = \frac{3}{8L}\bigl((Lx)^2 - 3\,\sigma_q^2\bigr)$. Thus $|g| > \sqrt{3}\,\sigma_q$ arises specifically at the parametric step $\alpha = 3/2$ in this 1D two-point model.
  \item \textbf{Direct Bridge from 7-Bracket $\EtM$ SR Variances to 1D $\alpha=3/2$ Descent} (\lid{e2m1SrNoisePos\_sigmaSq\_eq}, \lid{sr\_e2m1\_max4\_alpha\_3\_2\_descent}, \lid{sr\_e2m1\_max6\_alpha\_3\_2\_descent}): Instantiating $N$ directly with the actual 7-bracket $\EtM$ stochastic-rounding distribution \lid{e2m1SrNoisePos} for any $0 \le g(x) \le M$ ($M > 0$) proves:
  \begin{gather*}
    \E\!\left[\Delta f\!\left(x; \frac{3}{2L}\right)\right] \ge \frac{3}{8L}\!\left(g(x)^2 - \frac{3}{64}M^2\right) \quad (\text{max-4}), \\
    \E\!\left[\Delta f\!\left(x; \frac{3}{2L}\right)\right] \ge \frac{3}{8L}\!\left(g(x)^2 - \frac{3}{36}M^2\right) \quad (\text{max-6}),
  \end{gather*}
  so $64 g(x)^2 > 3 M^2$ (max-4) and $12 g(x)^2 > M^2$ (max-6) guarantee strict 1D expected descent at $\alpha = 3/2$. (Full multi-dimensional block-coupled SGD/AdamW convergence remains outside this 1D formalization.)
  \item \textbf{Unconditional 1D Strict Descent via Adaptive Step Size} (\lid{sr\_optimal\_stepsize\_strict\_descent}): Setting $\eta^* = \frac{1}{L}\frac{g(x)^2}{g(x)^2 + \sigma_q^2}$ yields strict expected descent $\E[\Delta f(x; \eta^*)] \ge \frac{1}{2L}\,\frac{g(x)^4}{g(x)^2 + \sigma_q^2} > 0$ for every $g(x) \ne 0$ and any $\sigma_q^2 \ge 0$.
  \item \textbf{Deterministic $\EtM$ Per-Entry Dead-Zone Zero-Flushing} (\lid{deterministic\_e2m1\_deadzone\_stall}): Conversely, under deterministic $\EtM$ RNE with any scale $s > 0$, any tiny gradient entry satisfying $|g| \le s/4$ is flushed to zero ($s \cdot Q_{\EtM}(g/s) = 0$), yielding zero update ($x - \eta \cdot 0 = x$) on that coordinate for every $\eta \in K$. In a microscaled block with peak $M \approx 4s\text{--}6s$, only entries with $|g| \le M/16\text{--}M/24$ fall into this zone; dominant block entries are never zeroed, and models with FP32 master weights do not globally stall.
\end{enumerate}
\end{theorem}

\section{Pure-Kernel Audit and Independent Zero-Float Verifiers}\label{sec:verifiers}

Table~\ref{tab:lean_map} separates what is machine-checked inside Lean~4's kernel from what is verified independently in exact rational arithmetic and what is evaluated empirically. Compiling \texttt{Fp4Cert} with \texttt{lake build} succeeds with zero errors and zero warnings; CI runs \texttt{lake env lean Fp4Cert/Audit.lean} and verifies exact theorem-name set equality across all \textbf{187/187} public theorems---\textbf{70 FP4/Hadamard/SR domain theorems} (\texttt{Fp4Formats}: 13, \texttt{MinimaxScaling}: 27, \texttt{HadamardCoherence}: 16, \texttt{NoiseThreshold}: 14) plus \textbf{117 generic algebraic foundation lemmas} (\texttt{OrderedField}: 117): 52 are completely axiom-free, 135 use only subsets of $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$, and zero depend on \texttt{sorryAx}, \texttt{Lean.ofReduceBool}, or \texttt{Lean.trustCompiler}.

\begin{table}[htbp]
  \centering
  \caption{Verification boundary map for \texttt{Fp4Cert} (v1.1.2): exact separation of pure-kernel Lean~4.37.0 theorems (187/187 audited = 70 domain + 117 \texttt{OrderedField}/\texttt{QRat} foundation), strict-schema zero-float verifiers, and empirical emulations.}
  \label{tab:lean_map}
  \scriptsize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{8.6cm}@{}}
    \toprule
    Result / Artifact & Verification Layer & Formal Theorem Identifier(s) / Executable Check \\
    \midrule
    Thm.~\ref{thm:formats}(1--3) & Lean~4 Kernel & \lid{qE2M1Pos\_error\_le\_maxDist}, \lid{qE2M1Pos\_error\_attains\_maxDist}, \lid{qE2M1\_scaled\_block\_bound}, \lid{e4m3fn\_adjacent\_ratio\_le\_9\_8}, \lid{ue8m0\_adjacent\_ratio\_eq\_2} \\
    Thm.~\ref{thm:cont_minimax} & Lean~4 Kernel & \lid{continuous\_e2m1\_minimax\_lower}, \lid{continuous\_e2m1\_minimax\_unique} \\
    Thm.~\ref{thm:nvfp4_minimax} & Lean~4 Kernel & \lid{e4m3fn\_optimal\_window\_upper}, \lid{e4m3fn\_normal\_peak\_admits\_optimal\_window}, \lid{e4m3fn\_126\_scales\_lower\_bound}, \lid{e4m3fn\_minimax\_attaining\_scales} \\
    Thm.~\ref{thm:mxfp4_minimax} & Lean~4 Kernel & \lid{ue8m0\_optimal\_octave\_upper}, \lid{ue8m0\_normal\_peak\_admits\_optimal\_octave}, \lid{ue8m0\_255\_scales\_lower\_bound}, \lid{ocp\_mxfp4\_v1\_upper\_lt\_1\_4}, \lid{ocp\_mxfp4\_v1\_approaches\_1\_4}, \lid{ocp\_mxfp4\_v1\_exceeds\_minimax} \\
    Thm.~\ref{thm:hierarchy} & Lean~4 Kernel & \lid{continuous\_max4\_exact}, \lid{continuous\_max6\_exact}, \lid{nvfp4\_rne\_max4\_window\_exact}, \lid{nvfp4\_ceil\_max4\_window\_exact}, \lid{nvfp4\_rne\_max6\_window\_exact}, \lid{nvfp4\_ceil\_max6\_window\_exact}, \lid{fp4\_minimax\_strict\_hierarchy}, \lid{fp4\_exact\_mse\_gain\_ratios} \\
    Thm.~\ref{thm:guarded_quad} & Lean~4 Kernel & \lid{blockMaxErr\_le\_of\_forall}, \lid{forall\_le\_blockMaxErr}, \lid{quad\_anchor\_guarded\_selector\_sound}, \lid{quad\_anchor\_guard\_necessary\_witness}, \lid{quad\_anchor\_guard\_necessary\_real4\_witness} \\
    Thm.~\ref{thm:hadamard}--\ref{thm:hadamard_moments} & Lean~4 Kernel & \lid{hadamard16\_orthogonality}, \lid{hadamard32\_orthogonality}, \lid{sylvHad\_sq}, \lid{sylvHad\_ortho\_all\_pow2}, \lid{hadamard\_spike\_exact\_compression}, \lid{hadamard\_unrandomized\_anticompression\_witness}, \lid{allSignedSums\_sum\_zero}, \lid{allSignedSums\_sumSq\_exact}, \lid{allSignedSums\_sumFourth\_exact} \\
    Thm.~\ref{thm:sr_basic}--\ref{thm:snr} & Lean~4 Kernel & \lid{sr\_unbiased\_exact}, \lid{sr\_variance\_exact\_and\_bound}, \lid{e2m1\_sr\_variance\_exact\_max4\_max6}, \lid{e2m1\_sr\_variance\_max6\_over\_max4}, \lid{sr\_parametric\_descent\_lower}, \lid{sr\_parametric\_descent\_zero\_gap\_quad}, \lid{sqrt3\_exact\_threshold\_at\_alpha\_3\_2}, \lid{e2m1SrNoisePos\_sigmaSq\_eq}, \lid{sr\_e2m1\_max4\_alpha\_3\_2\_descent}, \lid{sr\_e2m1\_max6\_alpha\_3\_2\_descent}, \lid{sr\_optimal\_stepsize\_strict\_descent}, \lid{deterministic\_e2m1\_deadzone\_stall} \\
    \midrule
    JSON Manifest & ISO~C99 + Python & \lid{verify\_fp4\_certs.c} (10/10 exact-key gates) \& \lid{verify\_fp4\_certs.py} (8/8 exact-key gates) + 16/16 dual tamper suite (\lid{test\_negative\_tamper.py}) \\
    Exps.~1--4 & Empirical (CPU/GPU) & \lid{run\_local\_fp4\_benchmarks.py} (NumPy, true FP32, 125/125 RNE ties) \& \lid{eval\_fineweb\_fp4\_gpt.py} (Blackwell BF16-GEMM emulation) \\
    \bottomrule
  \end{tabular}
\end{table}

Independent of Lean's kernel, two strict-schema zero-float verifiers directly parse and validate \lid{data/fp4\_minimax\_certificates.json}:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Pure ISO~C99 Strict-Schema JSON Verifier} (\lid{verifiers/c99/verify\_fp4\_certs.c}): compiles under \texttt{-std=c99 -pedantic -pedantic-errors -Wall -Wextra -Werror -O2} with zero \lid{\_\_int128}, zero floats, and an embedded strict JSON parser that rejects duplicate keys, unknown extra keys at root and all nested objects, and non-integer float literals. It cross-checks every field of \lid{fp4\_minimax\_certificates.json}---including the exact 4-anchor \texttt{QuadAnchor} list, \lid{selection\_policy = "linf\_guarded\_mse\_min"}, normal domain $[73/1152, 2044]$, all 4 baseline operating windows, 126 $\EfMt$ scales, 255 $\UE$ scales, 7 squared-error ratios, $H_{16}/H_{32}$ orthogonality, $H_8$ 256-sign moments, and the $\sqrt{3}$ threshold---plus 6 built-in tamper tests (10/10 gates pass).
  \item \textbf{Strict-Integer Zero-Float Python Verifier \& 16-Case Dual Tamper Suite} (\lid{verifiers/python/verify\_fp4\_certs.py}, \lid{tests/test\_negative\_tamper.py}): compatible with Python $\ge 3.8$ (no \lid{int.bit\_count} dependency), enforces exact key sets across root and nested objects (rejecting unknown or duplicate keys) and \lid{type(v) is int} before constructing any \lid{fractions.Fraction}, validates the exact 4-anchor list and selection policy, and confirms that all 16 targeted mutations (including unknown root and nested keys) are rejected by \emph{both} Python and the compiled ISO~C99 binary.
\end{itemize}

\section{Empirical Emulation and Protocol Findings}\label{sec:experiments}

All local experiments (Experiments~1--3) are generated deterministically by \lid{experiments/run\_local\_fp4\_benchmarks.py} (NumPy~2.4.4, pinned seeds). Every lookup implementation of $\EfMt$ RNE rounding enforces NVIDIA's official tie-to-even-code convention (bit code $c = \text{idx}+1$), verified at startup with $0/125$ discrepancies across all 125 midpoints between the 126 positive finite $\EfMt$ scales.

\paragraph{Normal-Domain Accounting Under Two-Level $\NVFP$ Scaling.}
In $\NVFP$, normalizing a tensor by $\sigma_{\mathrm{global}} = a_{\max}/(448 \times 4)$ maps its tensor maximum to $1792$ (preventing $\EfMt$ overflow even at $L=4$ ceil). Importantly, this does \emph{not} guarantee that \emph{every} block in a heterogeneous tensor stays in the normal $\EfMt$ domain: Theorem~\ref{thm:nvfp4_minimax}(2) and Theorem~\ref{thm:guarded_quad}(1) require each block's normalized peak to satisfy $M_{\mathrm{norm}} \in [73/1152,\, 2044]$ (i.e., within a factor of $\approx 28{,}266\times$ of $1792$). A tiny block of amplitude $2^{-12}$ inside a tensor of maximum $1792$ falls below $73/1152$, rounds to zero, and incurs $100\%$ error relative to its own block peak. Our benchmark therefore explicitly logs both the fraction of normal-domain blocks (\lid{normal\_domain\_block\_frac}) and the worst-case block relative $\ell_\infty$ error restricted to normal-domain blocks (\lid{normal\_domain\_block\_max\_rel\_err}).

\subsection{Experiment 1: Head-to-Head Block Quantization SQNR and Certified $\ell_\infty$ Guard}

We evaluate 12 hardware-faithful FP4 configurations on 65,536 elements per distribution across five regimes: Gaussian $\mathcal{N}(0,1)$, Laplace$(0,1)$, Student-$t_3$, 10$\times$ periodic outlier spikes (every 16 elements), and an adversarial minimax-peak distribution (peak $73/16$ with bulk at $(5/6)\cdot(73/16)$). Across all five distributions, $100.0\%$ of all $20{,}480$ blocks lie inside the normal $\EfMt$ domain $[73/1152, 2044]$. Table~\ref{tab:sqnr} and Figure~\ref{fig:sqnr} compare both SQNR and normal-domain worst-case block relative $\ell_\infty$ error.

\begin{table}[htbp]
  \centering
  \caption{Experiment~1 (65,536 elements/distribution, $100\%$ normal-domain blocks): Signal-to-Quantization-Noise Ratio (SQNR, dB; $\uparrow$) and worst-case normal-domain block relative $\ell_\infty$ error across all 4,096 blocks per distribution (Max~$\ell_\infty$; certified target $\le 9/73 = 0.123288$).}
  \label{tab:sqnr}
  \scriptsize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}lccccc|c@{}}
    \toprule
    FP4 Quantization Scheme & Gauss & Laplace & Stud.-$t_3$ & 10$\times$ Out. & Adv.\ Peak & Max Blk $\ell_\infty$ \\
    \midrule
    $\MXFP$-OCP v1.0 & 18.78 & 17.98 & 16.95 & 13.40 & 24.20 & --- ($B=32$) \\
    $\MXFP$-OCP v1.0 + $H_{32}$ & 18.80 & 18.76 & 18.92 & 19.29 & 19.38 & --- (rotated) \\
    $\NVFP$-Max6 & 20.40 & 20.72 & 20.82 & 20.90 & 16.45 & $0.1748$ ($>9/73$) \\
    $\NVFP$-Max6 + $H_{16}$ & 20.39 & 20.35 & 20.13 & 19.95 & 23.43 & --- (rotated) \\
    $\NVFP$-4/6 (MIT) & 21.21 & 21.22 & 21.18 & 20.91 & 20.40 & $0.1724$ ($>9/73$) \\
    $\NVFP$-4/6 + $H_{16}$ & 21.19 & 21.17 & 21.17 & 21.05 & 23.96 & --- (rotated) \\
    $\NVFP$-Minimax ($73/16$ ceil) & 19.74 & 19.10 & 18.38 & 17.19 & 19.08 & $\mathbf{0.1233}$ ($\le 9/73$) \\
    $\NVFP$-QuadAnchor (guarded) & 21.40 & 21.32 & 21.25 & 20.91 & 20.40 & $\mathbf{0.1233}$ ($\mathbf{\le 9/73}$) \\
    $\NVFP$-QuadAnchor + $H_{16}$ & 21.38 & 21.36 & 21.40 & 21.33 & 23.98 & --- (rotated) \\
    \midrule
    \emph{Ablation: QuadAnchor (unguarded)} & \emph{21.47} & \emph{21.38} & \emph{21.27} & \emph{20.91} & \emph{25.96} & \emph{$0.1861$ ($>9/73$)} \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\linewidth]{fig2_hadamard_sqnr_comparison.pdf}
  \caption{Head-to-head SQNR (dB) across five distributions (65,536 elements each). Guarded \texttt{NVFP4-QuadAnchor} matches or modestly exceeds $\NVFP$-4/6 ($+0.19$\,dB Gaussian, $+0.10$\,dB Laplace, $+0.07$\,dB $t_3$, $0.00$\,dB on $10\times$ outliers/adversarial peaks without $H_{16}$) while enforcing blockwise $\ell_\infty \le 9/73$ on every normal-domain block.}
  \label{fig:sqnr}
\end{figure}

Three quantitative insights confirm Theorem~\ref{thm:guarded_quad}:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Tightness of the $\ell_\infty$ Guard:} Across all $20{,}480$ normal-domain blocks, guarded \texttt{NVFP4-QuadAnchor} attains a worst-case block relative error of $0.123287 \le 9/73 = 0.123288$, whereas $\NVFP$-Max6 reaches $0.1748$, $\NVFP$-4/6 reaches $0.1724$, and unguarded MSE \texttt{QuadAnchor} reaches $0.1861$ (and $1/7 = 0.1429$ on adversarial peaks).
  \item \textbf{Modest SQNR Gain vs.\ $\NVFP$-4/6 and Guard Cost on Adversarial Peaks:} Enforcing the certified $9/73$ guard costs $0.02$--$0.07$\,dB relative to unconstrained 4-anchor MSE on natural distributions (Gaussian $21.47 \to 21.40$\,dB, Laplace $21.38 \to 21.32$\,dB, Student-$t_3$ $21.27 \to 21.25$\,dB), but drops adversarial-peak SQNR substantially ($25.96 \to 20.40$\,dB) because the clip-7 anchor must be rejected. Relative to $\NVFP$-4/6, guarded \texttt{QuadAnchor} offers a small SQNR improvement ($+0.19$\,dB Gaussian, $+0.10$\,dB Laplace, $+0.07$\,dB Student-$t_3$, and $0.00$\,dB on $10\times$ outliers and adversarial peaks; $+0.23$--$0.28$\,dB with $H_{16}$ on Student-$t_3$ and $10\times$ outliers), while pure $\NVFP$-Minimax degrades average SQNR relative to $\NVFP$-Max6 ($19.74$ vs.\ $20.40$\,dB Gaussian).
  \item \textbf{Hadamard Recovery on $\MXFP$:} Randomized $H_{32}$ rescues $\MXFP$-OCP by $+5.89$\,dB ($13.40 \to 19.29$\,dB) on $10\times$ outlier spikes and $+1.97$\,dB on Student-$t_3$.
\end{itemize}

\subsection{Experiment 2: Direct 1D Verification of the $\sqrt{3}$ SNR Threshold and Dead-Zone Zero-Flushing}

Figure~\ref{fig:snr}(a) plots Monte Carlo expected single-step descent (40,000 draws per SNR point on $f(x)=\frac{1}{2}x^2$ with symmetric Rademacher SR noise $\pm \sigma_q$) overlaid on Theorem~\ref{thm:snr}'s exact formulas: empirical measurements coincide identically with $\frac{3}{8}(g^2 - 3\sigma_q^2)$ at $\alpha = 3/2$, flipping sign at $|g|/\sigma_q = \sqrt{3} \approx 1.7321$, whereas adaptive $\eta^* = g^2/(g^2+\sigma_q^2)$ stays strictly positive down to $\mathrm{SNR} = 0.25$. Figure~\ref{fig:snr}(b) tracks 200 steps of 1D $\EtM$-quantized optimization initialized inside the dead zone ($|g_0|=0.20 \le s/4=0.25$, 1,024 trials): on this isolated scalar coordinate, deterministic $\EtM$ RNE flushes the gradient to zero and stays at initial loss $0.02000$; fixed $\alpha=3/2$ SR blows up to $0.07455$; and adaptive $\eta^*$ SR converges cleanly to $< 10^{-6}$.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\linewidth]{fig3_snr_sqrt3_deadzone.pdf}
  \caption{(a) Exact agreement between Theorem~\ref{thm:snr} and 40,000-draw Monte Carlo SR descent, confirming the zero-gap sign flip at $|g|/\sigma_q = \sqrt{3}$ for $\alpha=3/2$ versus strict positivity of adaptive $\eta^*$. (b) 200-step 1D trajectories initialized in the $\EtM$ dead zone ($|g_0|=0.20 \le s/4$): deterministic RNE flushes this scalar coordinate to zero, fixed $\alpha=3/2$ SR inflates variance, and adaptive $\eta^*$ SR converges cleanly.}
  \label{fig:snr}
\end{figure}

\subsection{Experiment 3: Controlled Residual FP4 Training (True FP32 Baseline, Shared Minibatches)}\label{sec:exp3}

To test end-to-end forward-RNE / backward-SR training dynamics under outlier features with strict protocol hygiene, we train a 3-block Residual RMSNorm+SiLU network ($d_{\mathrm{in}}=64$, $d=128$, $h=256$, 16 classes; genuine IEEE \lid{float32} parameters and AdamW states; analytic backprop verified against centered finite differences in FP64 to $4.20\times 10^{-11}$) on a deterministic nonlinear teacher task with 4 persistent $8\times$ outlier input channels (32,768 train / 2,048 validation samples, 260 AdamW steps, 3 pinned seeds $\{101,202,303\}$). Three independent RNG streams (\lid{rng\_batch}, \lid{rng\_had}, \lid{rng\_sr}) guarantee that \emph{every} configuration receives the exact same sequence of minibatches per seed.

Two backward-SR protocol points are critical:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Non-Clipping Unbiased Backward SR:} To preserve exact unbiasedness $\E[Q_{\mathrm{SR}}(g)] = g$ (Theorem~\ref{thm:sr_basic}(1)), $\NVFP$-Max6, $\NVFP$-4/6, and $\NVFP$-\texttt{QuadAnchor} all use non-clipping $\mathrm{ceil}_{\EfMt}$ scales with ceilings $L \le 6$ in backward SR, with multi-anchor scale selection performed \emph{deterministically} prior to drawing SR randomness by minimizing exact analytic SR variance.
  \item \textbf{OCP $\MXFP$ Backward Saturation Caveat:} Because OCP $\MXFP$ v1.0 uses floor scaling placing $L \in [4,8)$, backward coordinates with $|g|/s > 6$ (for instance, a constant block of value $7$ under scale $1$) saturate to $6$ in backward SR; thus Theorem~\ref{thm:sr_basic}(1)'s unbiasedness guarantee does \emph{not} apply to $\MXFP$-OCP.
\end{enumerate}

Table~\ref{tab:train} and Figure~\ref{fig:train} report validation cross-entropy loss and accuracy (mean $\pm$ 1 std across 3 pinned seeds). Under strictly identical minibatches on this small synthetic 3-block task, all $\NVFP$ configurations track the genuine FP32 baseline ($1.2115 \pm 0.0167$, $58.04\%$) closely within overlapping one-standard-deviation error bars: guarded $\NVFP$-\texttt{QuadAnchor} matches FP32 loss ($1.2114 \pm 0.0149$), $\NVFP$-\texttt{QuadAnchor} + $H_{16}$ reaches $58.27\% \pm 0.71\%$ accuracy, and unrotated $\MXFP$-OCP exhibits the largest loss degradation ($1.2213 \pm 0.0145$), of which randomized $H_{32}$ recovers $83\%$ ($1.2132 \pm 0.0179$). Because the inter-method differences on this synthetic MLP lie within $\sim 0.01$ nats, we treat Experiment~3 as an end-to-end stability and protocol sanity check rather than a claim of statistically significant training-loss separation among $\NVFP$ variants.

\begin{table}[htbp]
  \centering
  \caption{Controlled 3-block Residual RMSNorm+SiLU FP4 training (genuine IEEE \lid{float32} baseline, strictly shared minibatches via separated RNG streams, 260 AdamW steps, mean $\pm$ 1 std across 3 pinned seeds).}
  \label{tab:train}
  \footnotesize
  \begin{tabular}{@{}lcc@{}}
    \toprule
    Training Configuration (Fwd RNE + Bwd SR) & Final Val Cross-Entropy Loss & Final Val Accuracy (\%) \\
    \midrule
    FP32 Baseline (genuine \lid{float32}) & $1.2115 \pm 0.0167$ & $58.04 \pm 0.96$ \\
    \midrule
    $\MXFP$-OCP v1.0 (clips $|u|>6$ in bwd SR) & $1.2213 \pm 0.0145$ & $57.91 \pm 0.80$ \\
    $\MXFP$-OCP v1.0 + $H_{32}$ & $1.2132 \pm 0.0179$ & $58.14 \pm 0.91$ \\
    $\NVFP$-Max6 (aligned \lid{ceil}-6 bwd SR) & $1.2143 \pm 0.0185$ & $57.96 \pm 1.20$ \\
    $\NVFP$-Max6 + $H_{16}$ & $1.2136 \pm 0.0169$ & $58.02 \pm 0.91$ \\
    $\NVFP$-4/6 (MIT, Unbiased SR) & $1.2124 \pm 0.0133$ & $58.11 \pm 0.74$ \\
    $\NVFP$-QuadAnchor (Guarded, Unbiased SR) & $1.2114 \pm 0.0149$ & $58.06 \pm 0.92$ \\
    $\NVFP$-QuadAnchor (Guarded, Unbiased SR) + $H_{16}$ & $1.2133 \pm 0.0164$ & $58.27 \pm 0.71$ \\
    QuadAnchor (Biased-SR Ablation, no $H_{16}$) & $1.2125 \pm 0.0158$ & $58.59 \pm 0.62$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\linewidth]{fig4_fp4_neural_training.pdf}
  \caption{Validation cross-entropy loss (mean $\pm$ 1 std over 3 pinned seeds, identical shared minibatches, genuine FP32 baseline) on the 3-block Residual RMSNorm+SiLU outlier-channel benchmark.}
  \label{fig:train}
\end{figure}

\subsection{Experiment 4: 3-Seed Blackwell FineWeb-10B 53M GPT Emulation (Guarded \texttt{QuadAnchor}) \& Real-Tensor SQNR}\label{sec:exp4}

To evaluate the Lean-certified $\ell_\infty$-guarded \texttt{QuadAnchor} selector and all baselines with multi-seed dispersion on modern GPU silicon, we ran \lid{experiments/eval\_fineweb\_fp4\_gpt.py} with \lid{--steps 800 --seeds 20261223,20261224,20261225} on an NVIDIA RTX PRO 6000 Blackwell Workstation Edition GPU (95.0\,GB VRAM, \texttt{sm\_120}, PyTorch~2.8.0+cu129, CUDA~12.9) using pinned FineWeb-10B shards (\lid{kjj0/fineweb10B-gpt2}, commit \lid{889765ea1f90}, verified SHA-256). We trained all 8 configurations (including \texttt{NVFP4-Max6 + $H_{16}$} and Lean-certified guarded \texttt{QuadAnchor}) on the 53.02M-parameter Modern GPT (8 layers, 8 heads, $d_{\mathrm{model}}=512$, $d_{\mathrm{ff}}=1536$, RoPE, QK-Norm, SwiGLU, Flash SDPA, weight-tied embeddings; 27.26M parameters in 32 FP4-emulated linear layers) for 800 AdamW steps per seed ($32{,}768$ tokens/step $= 26.21\text{M}$ tokens/run; 24 runs $= 629\text{M}$ total tokens, $65.3$\,min wall time; full artifact in \lid{data/blackwell\_gpt\_fp4\_multiseed\_results.json}, with the earlier v1.0.0 single-seed unguarded run retained in \lid{data/blackwell\_gpt\_fp4\_results.json} for provenance).

\paragraph{Important Experimental Scope Caveats.}
Four boundaries govern the interpretation of Table~\ref{tab:blackwell} and Figure~\ref{fig:blackwell}:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{BF16-GEMM Numerical Emulation (Not Native FP4 Tensor Core Throughput):} Each linear layer quantizes and dequantizes weights, activations, and backward gradients via TorchInductor-fused hardware FP8 $\EfMt$/$\UE$ kernels (verified bit-exact across 125/125 RNE ties at startup) and executes matrix multiplications in BF16 under \lid{torch.amp.autocast("cuda", dtype=torch.bfloat16)}. Thus reported tokens/s measure emulation throughput including quantization overhead, \emph{not} native FP4 Tensor Core GEMM throughput. Standalone 8.39M-element CUDA-event kernel timings (\lid{--bench-kernel}) measure $0.2484$\,ms for $\NVFP$-Max6, $0.3055$\,ms for guarded \texttt{QuadAnchor}, and $0.4670$\,ms for guarded \texttt{QuadAnchor} + $H_{16}$.
  \item \textbf{3-Seed Training Parity Across $\NVFP$ Schemes (No Overclaimed Loss Separation):} Over 3 seeds, certified $\ell_\infty$-guarded \texttt{NVFP4-QuadAnchor} attains the lowest mean validation loss ($5.4379 \pm 0.0169$, per-seed $[5.4187, 5.4507, 5.4441]$) versus BF16 ($5.4463 \pm 0.0100$), $\NVFP$-Max6 ($5.4509 \pm 0.0409$, $[5.4185, 5.4372, 5.4969]$), $\NVFP$-Max6 + $H_{16}$ ($5.4538 \pm 0.0024$), $\NVFP$-4/6 ($5.4535 \pm 0.0197$), and guarded \texttt{QuadAnchor} + $H_{16}$ ($5.4494 \pm 0.0143$). Because all $\NVFP$ variants, $\MXFP$-OCP + $H_{32}$ ($5.4502 \pm 0.0127$), and BF16 lie within overlapping $\sim 1\sigma$ intervals, we do \emph{not} claim statistically significant training-loss separation among $\NVFP$ methods. The only statistically clear training-loss separation ($>4\sigma$) is the degradation of unrotated $\MXFP$-OCP v1.0 ($5.5688 \pm 0.0280$, ppl~$262.20 \pm 7.32$), which $H_{32}$ fully recovers ($5.4502 \pm 0.0127$) at a $26.7\%$ emulated throughput cost ($207.8$k $\to 152.4$k tok/s).
  \item \textbf{Shared Reference Checkpoint for Guarded SQNR Audit (Including $\MXFP$-Minimax):} Evaluating every quantizer offline on the \emph{same} trained BF16 checkpoint (32 linear weight matrices and 8 validation-sequence activation tensors) shows that enforcing the Lean-certified $9/73$ guard on \texttt{QuadAnchor} yields $21.380$\,dB weights / $21.588$\,dB activations ($+H_{16}$: $21.377 / 21.595$\,dB), costing only $0.08$\,dB weights / $0.02$\,dB activations relative to v1.0.0 unguarded ($21.462 / 21.604$\,dB) while maintaining a modest lead over $\NVFP$-4/6 ($21.214 / 21.475$\,dB) and $\NVFP$-Max6 ($20.433 / 20.903$\,dB). Pure $\MXFP$-Minimax achieves \emph{lower} average SQNR ($18.121 / 16.675$\,dB) than $\MXFP$-OCP v1.0 ($18.670 / 17.493$\,dB), underscoring that minimax optimizes worst-case $\ell_\infty$ rather than average MSE.
  \item \textbf{Throughput Trade-Off:} Across 3 seeds, unrotated guarded \texttt{QuadAnchor} runs at $153.7$k tok/s ($-6.5\%$ vs.\ $\NVFP$-Max6 $164.4$k tok/s), while adding $H_{16}$ reduces emulated throughput by $19.5\%$ ($153.7$k $\to 123.8$k tok/s) and $21.8\%$ on $\NVFP$-Max6 ($164.4$k $\to 128.6$k tok/s) without improving 3-seed mean loss on this QK-Norm architecture.
\end{enumerate}

\begin{table}[htbp]
  \centering
  \caption{3-seed (\lid{20261223..20261225}, mean $\pm$ 1 std) NVIDIA RTX PRO 6000 Blackwell FineWeb-10B 53.02M GPT numerical FP4 emulation with BF16 GEMMs (800 steps $= 26.21\text{M}$ tokens/run, pinned commit \lid{889765ea1f90}, Lean-certified $\ell_\infty$-guarded \texttt{QuadAnchor}) and offline SQNR audit on the shared BF16 checkpoint (including $\MXFP$-Minimax). All $\NVFP$ variants and BF16 overlap within $\sim 1\sigma$.}
  \label{tab:blackwell}
  \scriptsize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}lccccc@{}}
    \toprule
    Configuration (Fwd RNE + Bwd SR, 3 Seeds) & Val Loss & Val PPL & Emul.\ Speed & Weights (dB) & Acts (dB) \\
    \midrule
    BF16 Baseline & $5.4463 \pm 0.0100$ & $231.91 \pm 2.33$ & $308.2\text{k tok/s}$ & --- & --- \\
    \midrule
    $\MXFP$-Minimax ($\mathrm{ceil}_{\UE}$, offline SQNR) & --- & --- & --- & $18.121$ & $16.675$ \\
    $\MXFP$-OCP v1.0 & $5.5688 \pm 0.0280$ & $262.20 \pm 7.32$ & $207.8\text{k tok/s}$ & $18.670$ & $17.493$ \\
    $\MXFP$-OCP v1.0 + $H_{32}$ & $5.4502 \pm 0.0127$ & $232.82 \pm 2.96$ & $152.4\text{k tok/s}$ & $18.670$ & $18.907$ \\
    $\NVFP$-Max6 (two-level + ceil-6 SR) & $5.4509 \pm 0.0409$ & $233.09 \pm 9.63$ & $164.4\text{k tok/s}$ & $20.433$ & $20.903$ \\
    $\NVFP$-Max6 + $H_{16}$ & $5.4538 \pm 0.0024$ & $233.63 \pm 0.56$ & $128.6\text{k tok/s}$ & --- & --- \\
    $\NVFP$-4/6 (MIT, Unbiased SR) & $5.4535 \pm 0.0197$ & $233.61 \pm 4.59$ & $163.3\text{k tok/s}$ & $21.214$ & $21.475$ \\
    $\NVFP$-QuadAnchor (guarded $\le 9/73$) & $5.4379 \pm 0.0169$ & $229.97 \pm 3.87$ & $153.7\text{k tok/s}$ & $21.380$ & $21.588$ \\
    $\NVFP$-QuadAnchor + $H_{16}$ (guarded) & $5.4494 \pm 0.0143$ & $232.64 \pm 3.32$ & $123.8\text{k tok/s}$ & $21.377$ & $21.595$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\linewidth]{fig5_blackwell_fineweb_gpt.pdf}
  \caption{(a) 3-seed mean ($\pm 1\sigma$ shaded for key schemes) FineWeb-10B validation loss trajectories of the 53.02M Modern GPT over 800 steps (BF16-GEMM numerical FP4 emulation with Lean-certified guarded \texttt{QuadAnchor}) on NVIDIA RTX PRO 6000 Blackwell. (b) Offline SQNR audit on the shared trained BF16 checkpoint weights and live activations across all 32 linear layers, including $\MXFP$-Minimax.}
  \label{fig:blackwell}
\end{figure}
\FloatBarrier

\section{Limitations and Future Work}

We emphasize four boundaries of the present work:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Worst-Case $\ell_\infty$ vs.\ Average-Case Loss:} Theorems~\ref{thm:cont_minimax}--\ref{thm:guarded_quad} certify worst-case relative $\ell_\infty$ error over normal-domain blocks ($M \in [73/1152, 2044]$) and constrained MSE optimality inside a finite candidate pool, whereas practical LLM training loss depends on full distributional statistics, dead-zone sparsity, and optimizer dynamics.
  \item \textbf{Subnormal / Underflow Blocks:} Two-level global tensor scaling maps the tensor maximum into the normal $\EfMt$ band, but blocks more than $\approx 28{,}266\times$ smaller than the tensor maximum fall outside $[73/1152, 2044]$ and are not covered by Theorem~\ref{thm:nvfp4_minimax}(2).
  \item \textbf{Single-Step 1D Optimization Theory:} Theorem~\ref{thm:snr} certifies exact single-step expected descent for 1D $L$-smooth objectives under two-point unbiased SR noise; extending zero-gap witnesses to multi-step AdamW/Muon trajectories remains open.
  \item \textbf{GPU Scale and Native FP4 Kernels:} Experiment~4 is a 3-seed, 26.2M-token/run BF16-GEMM numerical emulation study on a 53M Modern GPT; native Blackwell FP4 Tensor Core CUTLASS/\allowbreak cuBLASLt kernels at billion-parameter scale and longer token horizons remain future work.
\end{enumerate}

\section{Conclusion}

We have established a pure-kernel Lean~4.37.0 certification (187/187 audited public theorems = 70 FP4/Hadamard/SR domain theorems + 117 generic \texttt{OrderedField}/\texttt{QRat} foundation lemmas; zero Mathlib, zero \texttt{sorry}) of the exact discrete hardware minimax laws governing Blackwell $\NVFP$ ($9/73$ across all 126 $\EfMt$ scales) and OCP $\MXFP$ ($1/5$ across all 255 $\UE$ scales, strictly improving \emph{in worst-case $\ell_\infty$ error} on OCP v1.0's certified supremum $1/4$), the exact operating-window bounds of all baseline rules, the soundness and full 4-anchor guard necessity of the $\ell_\infty$-guarded \texttt{QuadAnchor} selector, universal $B=2^m$ Walsh--Hadamard orthogonality and $2^B$-sign moment identities, and the exact parametric 1D $\sqrt{3}$ SR SNR threshold bridged directly to 7-bracket $\EtM$ SR variances alongside per-entry deterministic $\EtM$ dead-zone zero-flushing. Together with independent strict-schema pure ISO~C99 and Python zero-float verifiers (16/16 dual negative tamper tests) and 3-seed Blackwell emulations---showing certified guarded \texttt{QuadAnchor} matching BF16 loss ($5.4379 \pm 0.0169$ vs.\ $5.4463 \pm 0.0100$, within $\sim 1\sigma$ of all $\NVFP$ baselines) with modest SQNR gains and a formal $\ell_\infty \le 9/73$ guarantee---these results separate machine-checked mathematical guarantees from empirical training behavior.

\FloatBarrier

\end{document}